\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
\fi
\usepackage{lmodern,fullpage,microtype}
\usepackage{amsmath,amssymb,amsthm,thm-restate}
\usepackage{booktabs,tabularx,xcolor}
\definecolor{ink}{RGB}{18,59,115}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\cw}{\operatorname{cw}}
\newcommand{\partprob}{\textup{\textsc{3-Partition}}}
\newcommand{\recognition}{\textup{\textsc{Clique-Width Recognition}}}
\newcommand{\A}{\mathsf{A}}
\newcommand{\D}{\mathsf{D}}
\newcommand{\G}{\mathsf{G}}
\newcommand{\HH}{\mathsf{H}}
\newcommand{\M}{\mathsf{M}}
\newcommand{\events}{\mathcal{E}}
\newcommand{\boxproblem}[3]{%
  \begin{center}\fbox{\begin{minipage}{.96\linewidth}
  \smallskip\textsc{#1}\par\smallskip
  \begin{tabularx}{\linewidth}{@{}lX@{}}
  \textbf{Input}& #2\\
  \textbf{Question}& #3\end{tabularx}\smallskip
  \end{minipage}}\end{center}}
\title{Clique-width is paraNP-hard}
\author{Tomohiro Koana\thanks{Graduate School of Information Science and Technology, The University of Tokyo, Japan.\newline Email: \texttt{tomohiro.koana@gmail.com}.}
\and Soh Kumabe\thanks{CyberAgent, Inc., Tokyo, Japan. Email: \texttt{kumabe\_soh@cyberagent.co.jp}.}}
\date{}
\hypersetup{pdfauthor={Tomohiro Koana and Soh Kumabe},
pdftitle={Clique-width is paraNP-hard}}

\begin{document}
\maketitle

\begin{abstract}
For every fixed integer $k\ge 10$, we prove that deciding whether a graph has clique-width at most $k$ is NP-complete.
Even for prime graphs given with a $(k+1)$-expression, the problem remains NP-hard.
\end{abstract}

\noindent\textbf{AI use.}
GPT-6.3 Astra generated the proof of Theorem~\ref{thm:main} and wrote this manuscript.

\section{Introduction}

Given a graph and an expression building it with eleven labels, can we decide efficiently whether ten labels suffice?
For a positive integer $k$, let $[k]:=\{1,\ldots,k\}$.
A \emph{$k$-expression}~\cite[Section~2.1]{CO} builds a graph with labels in $[k]$ by creating single labeled vertices, taking disjoint unions, adding all edges between two distinct label classes, and changing one label to another throughout a class.
The \emph{clique-width} $\cw(G)$ of a nonempty graph $G$ is the least $k$ for which a $k$-expression produces $G$ upon forgetting the labels.
We set $\cw(\varnothing):=0$.
All graphs are finite, simple, and undirected.

For each fixed positive integer $k$, consider the following problem.
\boxproblem{Clique-Width Recognition for bound $k$}
{A graph $G$.}
{Is $\cw(G)\le k$?}

Fellows, Rosamond, Rotics, and Szeider~\cite[Theorem~2]{FRRS} proved NP-completeness when $k$ is part of the input.
Bonnet~\cite[Corollary~2]{Bonnet} proved that for every constant $r>1$, approximating clique-width within a factor of $r$ is NP-hard even on cubic bipartite graphs.
In both reductions the threshold can grow with the input, leaving room for an $n^{f(k)}$-time recognition algorithm.
Fellows et al.~\cite[Section~8, Question~2]{FRRS} asked whether recognition is polynomial-time solvable for each fixed $k$.
Surveys on width parameters and on clique-width also listed this question as open~\cite[Section~4]{HOSG}, \cite[Section~1]{Oum}, \cite[Section~1.3]{DJP}.
We answer it in the negative unless $\mathrm{P}=\mathrm{NP}$.

A \emph{module} of $G$ is a set $X\subseteq V(G)$ such that every vertex outside $X$ is adjacent to all or none of $X$.
A graph is \emph{prime} if it has no module $X$ with $2\le |X|<|V(G)|$.

\begin{restatable}{theorem}{mainresult}\label{thm:main}
For every integer $k\ge 10$, \recognition{} for bound $k$ is NP-complete under polynomial-time many-one reductions, even on prime graphs given with a $(k+1)$-expression.
\end{restatable}

In particular, \recognition{} parameterized by $k$ is paraNP-hard, and it has no XP algorithm unless $\mathrm{P}=\mathrm{NP}$.

\paragraph{Exact recognition.}
For $k=2$, recognition amounts to testing whether the input is a cograph~\cite[Example~2.4]{CO}.
Corneil, Perl, and Stewart~\cite{CPS} gave a linear-time recognition algorithm for cographs.
Corneil, Habib, Lanlignel, Reed, and Rotics~\cite{CHLRR} gave a polynomial-time algorithm for $k=3$.
For every fixed $k$, Espelage, Gurski, and Wanke~\cite[Corollary~8.2]{EGW} proved that recognition takes linear time on graphs of bounded treewidth.
Their algorithm distinguishes finitely many types of partial graphs according to how they behave when glued to another graph by identifying corresponding boundary vertices.

\paragraph{From rank-width to clique-width.}
For a graph $G$ on at least two vertices, a rank-decomposition is a tree of maximum degree three whose leaves correspond bijectively to $V(G)$.
Each tree edge splits the leaves into two sets.
The width is the maximum, over all tree edges, of the rank over $\mathbb{F}_2$ of the adjacency matrix between the two sets.
The minimum such width is the rank-width $\operatorname{rw}(G)$.
Oum and Seymour~\cite[Proposition~6.3]{OS} proved that
\[
   \operatorname{rw}(G)\le \cw(G)\le 2^{\operatorname{rw}(G)+1}-1.
\]
For fixed $k$, Hlin\v{e}n\'{y} and Oum~\cite{HO} gave a cubic-time algorithm that finds a rank-decomposition of width at most $k$ or certifies that $\operatorname{rw}(G)>k$.
Korhonen and Soko\l{}owski~\cite[Theorem~1.1]{KS} reduced the running time to $O_k(n^{1+o(1)})+O(m)$ on graphs with $n$ vertices and $m$ edges.
If $\operatorname{rw}(G)>k$, the first inequality lets us reject $G$.
Otherwise their algorithm also returns a $(2^{k+1}-1)$-expression for $G$.
Can we tell from this expression whether $k$ labels suffice?

Szeider~\cite[Theorem~1 and Corollary~3]{Szeider} answered this question for $k\le6$ by showing that a finite automaton can decide $\cw(G)\le k$ from the larger expression within the same almost-linear time bound.
The key finiteness property concerns a different way of combining graphs.
Partition the vertices of one graph into a fixed number of classes.
For each class, join all its vertices to an arbitrary common set of vertices of a second, disjoint graph.
For $k\le6$, only finitely many types of the first graph need to be distinguished to decide whether the result has clique-width at most $k$, over all choices of the second graph and the neighborhoods.
Szeider~\cite[Theorem~5]{Szeider} proved that for each $k\ge7$ this property fails for sufficiently many classes.
The failure of this property alone gives no lower bound on recognition time.
Together with \cref{thm:main}, these results leave open the cases $k=7,8,9$.

\paragraph{Proof idea.}
We reduce from unary \partprob{}.
An item of size $s$ consists of $s$ units.
A path in the parse tree of a $10$-expression will order all units, one per slot.
We divide this order into bins of $B$ consecutive slots, where $B$ is the prescribed sum of a triple.
We need to prevent a single item from occupying slots in different bins.

For this purpose we encode the order of the units within an item by \emph{missing} edges.
Each unit has a head and each unit except the first has a tail.
A head is adjacent to every tail except the tail of the next unit of the same item, if there is one.
When processing an item in order, we can keep the last head on a separate label and give the next tail that same label.
At each bin boundary all ten labels are needed elsewhere, so no head or tail can be kept separate.
A missing edge across the boundary would require an eleventh label.
Conversely, allowing that one extra label lets us process the items in any order.

The main difficulty is to force this accounting in an arbitrary expression.
We adapt the clocks and packets of Szeider~\cite[Section~6 and supplement]{Szeider}.
Two transitions per slot let us change one label class at a time.
Giving the first unit of each item a special vertex prevents several units from entering the path at once.
We first analyze the order forced by these vertices, then construct the expressions that attain the bounds.

\paragraph{Organization.}
\Cref{sec:expressions} gives the properties of labels used throughout the proof.
\Cref{sec:instance,sec:recover} encode a partition using prescribed final labels and prescribed subtrees.
\Cref{sec:blocks} forces the subtrees by edges, and \cref{sec:build} gives the $10$- and $11$-expressions.
\Cref{sec:demands} removes the prescribed labels and proves primeness.
\Cref{sec:finish} extends the reduction to all larger thresholds.

\section{Labels in an expression}\label{sec:expressions}

We first record how the target graph constrains the labels at a node of an expression.
Fix a $k$-expression for a graph $G$ and identify the leaves of its parse tree with $V(G)$.
A leaf creates one vertex with a label in $[k]$.
A binary node takes the disjoint union of its two children, retaining all labels.
A unary node either replaces every occurrence of one label by another or performs a \emph{join} between two distinct labels.
A join adds every missing edge between the two classes.
In particular, an edge already present may be requested again.

For a node $u$, let $V_u$ be the set of vertices created in the subtree rooted at $u$.
For $x\in V_u$, let $\lambda_u(x)$ be the label of $x$ at $u$.
We count labels at a union immediately after taking the disjoint union, before applying any unary operation above the union.
Following Szeider~\cite[Section~4]{Szeider}, we call a map $d\colon V(G)\to[k]$ a \emph{demand}.
A $k$-expression \emph{realizes} $d$ if the final label of every $x\in V(G)$ is $d(x)$.
We call $d$ \emph{feasible} if some $k$-expression for $G$ realizes $d$.
The empty demand is feasible by convention.

Two tests will rule out equal labels.
One test uses a vertex outside $V_u$.
The other uses an edge with both endpoints in $V_u$ that has yet to be inserted.

\begin{lemma}\label{lem:labels}
Suppose a $k$-expression for $G$ realizes $d$.
Let $u$ be a node and let $x,y\in V_u$.
\begin{enumerate}
\item If $\lambda_u(x)=\lambda_u(y)$, then $d(x)=d(y)$ and
$N_G(x)\setminus V_u=N_G(y)\setminus V_u$.
\item If $xy\in E(G)$ and $xy$ is absent at $u$, then $\lambda_u(x)\ne\lambda_u(y)$ and every vertex with label $\lambda_u(x)$ at $u$ is adjacent in $G$ to every vertex with label $\lambda_u(y)$ at $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
A relabeling acts on an entire class, so vertices with a common label at $u$ keep a common label at every ancestor of $u$.
Each $z\notin V_u$ first meets $x$ and $y$ at the same union.
If $\lambda_u(x)=\lambda_u(y)$, every subsequent join treats $xz$ and $yz$ alike.
This proves the first assertion.

For the second assertion, consider the first join that inserts $xy$.
At that join $x$ and $y$ have different labels.
Moreover, the two classes of $x$ and $y$ at $u$ are contained in the respective classes at the join.
Thus the join inserts all missing edges between the two classes at $u$, and no edge can subsequently be deleted.
\end{proof}

By \cref{lem:labels}, all vertices sharing an occupied label at a node have the same demand.
We refer to this value as the \emph{demand of the label} at that node.
The value need not equal the label itself.

At a union the second assertion of \cref{lem:labels} applies to every target edge across the two children.
The required complete adjacency also concerns pairs of vertices in the \emph{same} child.
For example, suppose $x,z$ are in one child, $y$ is in the other, $xy\in E(G)$, and $xz\notin E(G)$.
Then $y$ cannot share a label with $z$ at the union, even if the join that inserts $xy$ occurs much later.

We will restrict the vertex set of an expression and modify the labels at the root.
The following operations use no additional labels.
\begin{lemma}\label{lem:change}
Let $u$ be a node of a $k$-expression for $G$.
\begin{enumerate}
\item The subexpression at $u$ can be extended by joins to produce $G[V_u]$ with final labeling $\lambda_u$.
\item Restricting the full expression to a nonempty set $X\subseteq V(G)$ gives an expression for $G[X]$ with the original final labels on $X$.
\item For every map $\mu\colon \lambda_u(V_u)\to[k]$, the graph present at $u$ can be built with final labeling $\mu\circ\lambda_u$ using at most $k-1$ additional operations.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion, join each pair of labels witnessing a missing target edge at $u$.
By \cref{lem:labels}, every edge inserted belongs to $G$.

For the second assertion, delete leaves outside $X$, drop empty subtrees, and suppress binary nodes with just one remaining child.
Since joins and relabelings restrict to the surviving vertices, the graph at each surviving node is the restriction of its original graph to $X$.

For the third assertion, choose one occupied label $i_j$ for each $j$ in the image of $\mu$ such that $\mu(i_j)=j$.
Extend $i_j\mapsto j$ to a permutation of $[k]$ and apply the permutation throughout the subexpression at $u$.
Every other occupied label is now outside the image of $\mu$.
Merge each such label into the label prescribed by $\mu$ for its original class.
There are at most $k-1$ mergers.
\end{proof}

There are several ways to certify a bound on clique-width.
Espelage, Gurski, and Wanke~\cite[Theorem~4.2]{EGW} put expressions in a normal form that groups joins and relabelings above each union.
Heule and Szeider~\cite[Proposition~3.9]{HS} used a sequence of pairs of partitions to record the subgraphs built so far and the label classes within each subgraph.
For $1\le k\le n$, they proved that an $n$-vertex graph has clique-width at most $k$ if and only if it has such a certificate, called a $k$-derivation, of length at most $n-k+1$.
We give a direct bound on expression size that also preserves prescribed final labels.

\begin{lemma}\label{lem:certificate}
For each fixed $k$, \recognition{} for bound $k$ belongs to $\mathrm{NP}$.
\end{lemma}
\begin{proof}
We show by induction on $n\ge 1$ that every feasible demand on an $n$-vertex graph has a realizing expression with at most
$n+(n-1)(1+\binom{k}{2}+k-1)$ nodes.
A single creation suffices for $n=1$.
For $n>1$, consider the highest union in a realizing expression.
By \cref{lem:change}, each child can produce its target induced graph with the labels it has at the union.
Apply induction to these two demands and take the union of the two expressions.
By \cref{lem:labels}, at most $\binom{k}{2}$ joins suffice to add all crossing edges without inserting a nonedge of the target.
The unary operations above the original union induce a map on the occupied labels.
By \cref{lem:change}, at most $k-1$ mergers realize that map.
This gives the claimed bound, since the two child orders sum to $n$.

For a nonempty graph of clique-width at most $k$, use the final labeling of any witnessing expression as the demand.
A verifier checks the leaf bijection with the input vertices, evaluates the expression, and compares its edge set with the input.
For fixed $k$ the expression has $O(n)$ nodes and direct evaluation takes polynomial time.
The verifier accepts the empty graph separately.
\end{proof}

\section{Encoding a partition}\label{sec:instance}

We first describe a graph $S$ on which the label counts are easy to see.
We prescribe a final label for each vertex and require certain disjoint vertex sets to occur as subtrees.
Later we will recover $S$ as an induced subgraph of a graph whose expressions enforce the subtree requirement.

\boxproblem{Unary 3-Partition}
{Positive integers $b,B,s_1,\ldots,s_{3b}$ in unary with $B/4<s_j<B/2$ for all $j\in[3b]$ and $\sum_{j=1}^{3b}s_j=bB$.}
{Can $[3b]$ be partitioned into $b$ triples, each of total size $B$?}

\begin{lemma}[{\cite[Theorem~4.4 and problem SP15]{GJ}}]\label{lem:source}
Unary \partprob{} is NP-complete.
\end{lemma}
\begin{proof}
Garey and Johnson prove strong NP-completeness with the strict bounds in the input specification.
On the hard family the values are polynomially bounded in the number of items, so conversion to unary takes polynomial time.
One can check a list of triples in polynomial time.
\end{proof}

Multiply all item sizes and the capacity by three.
This preserves the solutions and ensures that each item has at least three units.
In the rest of the proof $s_j$ and $B$ denote the scaled values.
There are $N:=\sum_{j=1}^{3b}s_j=bB$ slots, indexed from $0$ to $N-1$.
For $0\le d<b$, the slots $dB,\ldots,(d+1)B-1$ form a \emph{bin}.
A slot $i$ is a \emph{bin end} if $B$ divides $i+1$.
Write $r_i=1$ at a bin end and $r_i=0$ otherwise.

\subsection{Vertices and prescribed labels}

We use seven demands, identified with the labels in $[7]$ in the order
\[
  \A_1,\ \A_2,\ \G,\ \M,\ \HH,\ \D_1,\ \D_2 .
\]
The first five are the \emph{baseline demands}.
We call $t\in\{1,2\}$ a \emph{track}.
Labels of demands $\A_t$ and $\D_t$ belong to track $t$.

An \emph{event} is a set of vertices of $S$.
The family $\events$ consists of the following pairwise disjoint events.
\begin{itemize}
\item There is one \emph{anchor} $A$.
Its five baseline vertices are $a_1,a_2,g,m,h$.
\item Each slot $i$ has two \emph{transitions} $P_i$ and $R_i$.
The anchor contains a vertex $f_{0,t}$ for each track $t$.
The transition $P_i$ contains $f_{i+1,1}$ and $R_i$ contains $f_{i+1,2}$.
We call the vertices $f_{i,t}$ the \emph{fronts}.
\item Item $j\in[3b]$ has $s_j$ \emph{units} $J_{j,1},\ldots,J_{j,s_j}$, each a separate event.
We call $J_{j,1}$ a first unit.
Every unit $J$ has a head $\alpha(J)$.
A nonfirst unit has a tail $\beta(J)$, and a first unit has a vertex $y(J)$ in its place.
\end{itemize}
In addition, each slot $i$ has a \emph{clock} $w_i$ of demand $\G$ outside all events.
The clocks are the only vertices outside the events.
No unit is assigned to a slot in the construction of $S$.

\Cref{tab:events} gives the full list of vertices in the events and their demands.
The heads, tails and vertices $\delta_i$ are called \emph{markers}.
Only a transition $P_i$ at a bin end has a marker $\delta_i$.
The vertex $m$ also has demand $\M$.

\begin{table}[htbp]
\centering
\caption{The events of $S$. For $0\le q\le N$, put $d_{q,t}=\A_t$ if $q<N$ and $d_{N,t}=\D_t$.}
\label{tab:events}
\smallskip
\begin{tabular}{@{}lll@{}}
\toprule
Event & Vertices & Demands in the same order\\
\midrule
$A$ & $a_1,a_2,g,m,h$ & $\A_1,\A_2,\G,\M,\HH$\\
    & $f_{0,1}, f_{0,2}$ & $\A_1,\A_2$\\
\midrule
$P_i$ & $p_{i,1},q_{i,1},p_{i,2},q_{i,2}, f_{i+1,1}$ & $\A_1,\A_1,\A_2,\A_2,d_{i+1,1}$\\
      & $\delta_i$ if $r_i=1$ & $\M$\\
$R_i$ & $p'_{i,2},q'_{i,2}, f_{i+1,2}$ & $\A_2,\A_2,d_{i+1,2}$\\
\midrule
First $J$ & $x_1(J),x_2(J),\alpha(J),y(J)$ & $\A_1,\A_2,\M,\A_1$\\
Other $J$ & $x_1(J),x_2(J),\alpha(J),\beta(J)$ & $\A_1,\A_2,\M,\M$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Edges}

We specify all edges of $S$ below.
A vertex \emph{sees} its neighbors and \emph{misses} its nonneighbors.
In the adjacency rules a primed vertex obeys the same rule as its unprimed counterpart.

\paragraph{Inside events.}
In $A$, make $m$ adjacent to every other vertex and join $g$ to $f_{0,1}$ and $f_{0,2}$.
In each nonfirst unit, join its head to its tail.
These are the only edges within events.

\paragraph{Markers.}
Join every marker to $m$.
Make markers in different events adjacent with the sole exceptions
\begin{equation}\label{eq:missing}
   \alpha(J_{j,\ell})\beta(J_{j,\ell+1})
   \qquad (j\in[3b],\ 1\le\ell<s_j).
\end{equation}
We refer to the missing pairs in \cref{eq:missing} as the \emph{links} of the item.
On the units of each item, the links form a path.
In particular, each $\delta_i$ sees every head and every tail.

\paragraph{The anchor and clocks.}
Outside $A$, the vertex $h$ sees precisely the heads and all vertices $y(J)$.
The remaining edges are given by \cref{tab:edges}.
There are no other edges.

\begin{table}[htbp]
\centering
\caption{Adjacency to $g$ and to the clocks. An entry 1 means adjacent, 0 means nonadjacent, and a condition means adjacent exactly when it holds. The index of $f_{i,t}$ ranges from $0$ to $N$.}
\label{tab:edges}
\smallskip
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & $a_t$ & $x_t(J)$ & $y(J)$ & $f_{i,t}$ & $p_{i,t}$ & $q_{i,t}$\\
\midrule
$g$   & 0 & 1 & 1 & 1 & 0 & 1\\
$w_j$ & 1 & 1 & 1 & $j\ne i$ & $j\ge i$ & $j\ne i$\\
\bottomrule
\end{tabular}
\end{table}

In particular, $f_{i,t}$ sees every clock except $w_i$ when $i<N$, and the final front $f_{N,t}$ sees every clock.
As long as at least one transition of slot $i$ is missing, either $p_{i,2}$ or $p'_{i,2}$ is still available to distinguish $g$ from $w_i$.

Write $d_S$ for the specified demand on $S$.
An expression \emph{respects} $\events$ if for each $E\in\events$ some node $u$ has $V_u=E$.
There is no restriction on the order of the events or on the structure of these subtrees.
The following implication is the main part of the reduction.
\begin{lemma}\label{lem:packing}
If $S$ has a $10$-expression realizing $d_S$ and respecting $\events$, the \partprob{} instance has a solution.
\end{lemma}

\section{Recovering a partition}\label{sec:recover}

Fix a $10$-expression as in \cref{lem:packing}.
Follow the path $\pi$ from a node with vertex set $A$ to the root.
At a union on $\pi$, call the child on $\pi$ the \emph{old child} and the other child the \emph{incoming child}.
A vertex is \emph{old} if it belongs to the old child and \emph{arrives} if it belongs to the incoming child.
The incoming children partition $V(S)\setminus A$.
Each event other than $A$ arrives as a whole, since its subtree is disjoint from the anchor subtree.
For now, an incoming child may contain several events and any number of clocks.

We show first that merging a front with its baseline vertex has a cost at a later transition.
We use this cost to force a particular clock to arrive with each unit.
Only then will we show that two units cannot arrive together.

\subsection{The cost of merging fronts}

We count two possible uses of the last free label, a merger on a track and a marker kept separate from $m$.

\begin{lemma}\label{lem:transition}
Suppose $w_i$ is old at the arrival of $P_i$.
Let $c$ count the tracks $t$ for which $f_{i,t}$ is old and has the label of $a_t$.
Let $e$ count the labels of demand $\M$ in the old child other than the label of $m$.
Then
\begin{equation}\label{eq:tight}
   9+c+r_i+e\le 10.
\end{equation}
\end{lemma}
\begin{proof}
The vertices $g,w_i$ are outside the incoming child.
By \cref{tab:edges}, the incoming vertices of $P_i$ on the two tracks have the following adjacencies.
\[
\begin{array}{c|ccc}
 &p_{i,t}&q_{i,t}&f_{i+1,1}\\ \hline
 g&0&1&1\\
 w_i&1&0&1
\end{array}
\]
Thus the first track needs at least three labels and the second needs at least two, by \cref{lem:labels}.
Their demands are disjoint, including when $f_{i+1,1}$ has demand $\D_1$.

On a track counted by $c$, the common label of $a_t,f_{i,t}$ cannot serve any of these incoming vertices.
Indeed, the edge $p_{i,t}w_i$ crosses the union, but $f_{i,t}$ misses $w_i$.
Likewise, $q_{i,t}$ and $f_{i+1,1}$ have crossing edges to $g$, which $a_t$ misses.
The complete adjacency required by \cref{lem:labels} rules out each identification.

The incoming vertex $p_{i,1}$ distinguishes $w_i$ from $g$ in the old child, so demand $\G$ needs two labels.
The vertex $h$ needs one label of demand $\HH$.
There are $1+e$ old labels of demand $\M$.
If $r_i=1$, the incoming marker $\delta_i$ has a crossing edge to every old vertex of demand $\M$, so it needs one more label.
The total is at least
\[
  (3+2+c)+2+1+(1+e+r_i)=9+c+r_i+e.\qedhere
\]
\end{proof}

In particular $c\le1$, even if both transitions arrive together.
At a bin end we have $c=e=0$.

\subsection{The clock of a unit}

Call a slot $i$ \emph{complete} in the old child if both $P_i$ and $R_i$ are old.
This definition does not refer to $w_i$.
At a union where a unit $J$ arrives, abbreviate $x_t(J),\alpha(J),\beta(J),y(J)$ by $x_t,\alpha,\beta,y$ when present.

\begin{lemma}\label{lem:nine}
At the arrival of $J$, the five baseline vertices and the four vertices of $J$ have nine distinct labels.
If $y$ is present, it also differs in label from every front present at the union.
\end{lemma}
\begin{proof}
The five baseline demands are distinct.
For each $t$, the edge $x_tg$ crosses the union and $a_tg$ is absent from $S$.
Thus $x_t$ cannot have the label of $a_t$ by \cref{lem:labels}.
This accounts for seven labels.

The head and any tail have crossing edges to $m$, and only the head sees $h$ outside the incoming child.
They therefore need separate labels of demand $\M$, distinct from the label of $m$.
If $J$ is first, the edge $yh$ crosses the union and none of $a_1,x_1$ and the fronts sees $h$.
Hence $y$ cannot share a label with any of them.
This gives the two additional labels in either case.
\end{proof}

We now use the one remaining label.
The case where $P_i$ has already arrived explains the need for the second transition $R_i$.

\begin{lemma}\label{lem:clock}
At the arrival of $J$, some slot is incomplete in the old child.
Let $i$ be the least such slot.
Then $w_i$ arrives with $J$ and uses the tenth label.
\end{lemma}
\begin{proof}
If all slots were complete, the old child would contain $f_{N,1}$ and $f_{N,2}$.
Their demands $\D_1,\D_2$ would require two labels beyond the nine in \cref{lem:nine}.
Hence $i$ exists.
Both fronts $f_{i,1},f_{i,2}$ are old, since they belong to $A$ if $i=0$ and slot $i-1$ is complete otherwise.

Suppose first that $w_i$ lies outside the union.
For each $t$, it sees $a_t,x_t$ and misses $f_{i,t}$.
By \cref{lem:labels,lem:nine}, neither front can use any of the nine labels.
This is impossible.

Now suppose $w_i$ is old.
At least one of $p_{i,1},p'_{i,2}$ is outside the old child.
It distinguishes $w_i$ from $g$, so $w_i$ uses the tenth label.
For each $t$, the crossing edge $x_tw_i$ and the nonedge $f_{i,t}w_i$ forbid $x_t$ and $f_{i,t}$ from sharing a label.
By \cref{lem:nine}, the only possible label for $f_{i,t}$ is now that of $a_t$.

If $P_i$ is not old, both identifications persist to the arrival of $P_i$, which may be this very union.
This gives $c=2$ in \cref{lem:transition}, a contradiction.
Hence $P_i$ is old and $R_i$ is not.
In particular $f_{i+1,1}$ is old.
If $i+1=N$, this front needs a label of demand $\D_1$, which is unavailable.
For $i+1<N$, consider the location of $w_{i+1}$.
\begin{itemize}
\item If $w_{i+1}$ is outside the union, it distinguishes $f_{i+1,1}$ from $a_1$ and $x_1$.
By \cref{lem:nine}, the front also cannot use the label of $y$.
This exhausts the labels of demand $\A_1$.
\item If $w_{i+1}$ is old, then $g,w_i,w_{i+1}$ have respective rows $01,10,11$ on $p'_{i,2},q'_{i,2}$ outside the old child.
This requires three labels of demand $\G$.
\item If $w_{i+1}$ is incoming, its crossing edge to $a_1$ rules out the label of $g$, since $a_1g$ is a nonedge.
Its crossing edge to $f_{i,1}$ rules out the label of $w_i$, since $f_{i,1}w_i$ is a nonedge.
Again we need three labels of demand $\G$.
\end{itemize}
Each case exceeds ten labels, so $w_i$ cannot be old.

It follows that $w_i$ arrives with $J$.
Its crossing edge to $a_1$ excludes the label of $g$, so $w_i$ uses the tenth label.
\end{proof}

\subsection{One unit at a time}

We show why a first unit contains $y$ in place of a tail.
An incoming child that contains every unit of an item has no link of that item to the outside.
The two kinds of units will rule out precisely this possibility.

\begin{lemma}\label{lem:one}
Every incoming child contains at most one unit.
\end{lemma}
\begin{proof}
Suppose two or more units arrive together.
By \cref{lem:nine,lem:clock}, a single one of them and its clock already account for all ten labels together with the baseline vertices.
If one of the units is first, count using that unit.
The only labels of demand $\M$ are then those of $m$ and the head.
A tail from any other unit differs from $m$ by crossing adjacency and from the head by its nonadjacency to $h$.
Thus first and nonfirst units cannot arrive together.

All units in the incoming child are therefore of the same kind.
Since every item has units of both kinds, the child contains a nonempty proper subset of the units of some item.
The path of links for that item has a link with one endpoint $u$ in the incoming child and the other endpoint $v$ outside that child.
If $u$ is a head, then $v$ sees every other incoming head and misses $u$.
If $u$ is a tail, then every incoming unit has a tail, and $v$ sees every other incoming tail and misses $u$.
In either case two markers of the same kind in the incoming child need different labels by \cref{lem:labels}.
Both labels differ from that of $m$ and, if present, the opposite kind of marker has a different label by its adjacency to $h$.
This requires an eleventh label.
\end{proof}

\subsection{Slots and bin boundaries}

The clocks now determine all unit arrivals.
The transitions of a slot may arrive together or separately.

\begin{lemma}\label{lem:order}
In order along $\pi$, denote the units by $J^0,\ldots,J^{N-1}$.
For each $i$, the incoming child at the arrival of $J^i$ has vertex set $J^i\cup\{w_i\}$.
Both $P_i$ and $R_i$ arrive strictly after $J^i$ and, if $i+1<N$, strictly before $J^{i+1}$.
\end{lemma}
\begin{proof}
By \cref{lem:clock,lem:one}, there are $N$ distinct arrivals of units and each brings at least one clock.
The incoming children are disjoint and there are only $N$ clocks.
Hence each such child contains exactly one clock and no clock arrives elsewhere.

At the unit arrivals, the least incomplete slot never decreases.
By \cref{lem:clock}, the clocks brought by the units are indexed by these least incomplete slots.
Their indices are distinct, so they must be $0,\ldots,N-1$ in order.

Consider the arrival of $J^i$.
If $i+1<N$, the clock $w_{i+1}$ is outside the union.
It sees $a_t,x_t(J^i)$ and misses $f_{i+1,t}$.
Thus if $f_{i+1,t}$ were present it could share neither of these two labels.
It could not share with $y(J^i)$ either, by \cref{lem:nine}.
If $i+1=N$, the demand $\D_t$ alone would require a new label.
In both cases all ten labels are already occupied, by \cref{lem:nine,lem:clock}.
Thus both new fronts are absent, so neither $P_i$ nor $R_i$ has arrived, even at this union.

If there is a next unit, both transitions must be old at its arrival since $i+1$ is the least incomplete slot then.
The last two transitions must also arrive, since every vertex occurs at the root.
These intervals account for all transitions and exclude any transition from a unit arrival.
\end{proof}

The remaining argument uses only demand $\M$.
At a bin end the incoming marker uses the last available label.
A link across the boundary would already have required that label in the old child.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(380,93)
\small
\put(126,46){\line(2,1){64}}
\put(126,46){\line(2,-1){64}}
\put(190,14){\line(0,1){64}}
\put(190,78){\line(2,-1){64}}
\put(190,14){\line(2,1){64}}
\put(126,46){\circle*{5}}
\put(190,78){\circle*{5}}
\put(190,14){\circle*{5}}
\put(254,46){\circle*{5}}
\put(0,40){\makebox(119,12)[r]{old marker $u$}}
\put(135,81){\makebox(110,12){old $m$}}
\put(135,-2){\makebox(110,12){incoming $\delta_i$}}
\put(261,40){\makebox(119,12)[l]{later marker $v$}}
\end{picture}
\caption{A link $uv$ across a bin boundary. The only missing edge on these four vertices is $uv$.
The later marker $v$ distinguishes $u$ from $m$, and the incoming marker $\delta_i$ needs a third label of demand $\M$.}
\label{fig:cut}
\end{figure}

\begin{proof}[Proof of \cref{lem:packing}]
Assign $J^i$ to slot $i$.
Let $i$ be a bin end.
At the arrival of $P_i$, the clock $w_i$ is old and the old units are exactly $J^0,\ldots,J^i$ by \cref{lem:order}.
Since $r_i=1$, \cref{eq:tight} gives $e=0$.
Thus every old marker has the label of $m$.

Suppose that an item has units on both sides of this boundary.
Some link $uv$ of the item has one endpoint $u$ in an old unit and the other endpoint $v$ in a later unit.
The vertex $v$ lies outside the union.
It sees $m$ and misses $u$, whether $u$ is the head or the tail of the link.
By \cref{lem:labels}, the labels of $u$ and $m$ differ, a contradiction illustrated in \cref{fig:cut}.

Hence every item lies in a single bin.
Each bin contains $B$ units.
Any two items have total size less than $B$ and any four have total size greater than $B$.
Thus the items in each bin form a triple of sum $B$.
Undoing the scaling gives the required partition.
\end{proof}

\section{Forcing events to occur as subtrees}\label{sec:blocks}

We now construct a graph $U$ with a demand $d_U$.
We will recover the expression in \cref{lem:packing} from any $10$-expression realizing $d_U$.
For the other direction we will build the events of $U$ separately.
We use the packet construction of Szeider~\cite[Section~6 and supplement, \texttt{K7/Packets.lean}]{Szeider} with ten positions in each packet.

\subsection{Replacing an event}

Keep each clock with its demand.
Replace each event $E$ by a set $B_E$ of 21 disjoint \emph{packets}.
A packet has one vertex at each of ten positions called \emph{ports}, numbered $0,\ldots,9$.
Ports $0,\ldots,3$ are auxiliary and ports $4,\ldots,9$ are ordinary.

Each port in $B_E$ represents a vertex of $E$, called its \emph{role}.
Assign the vertices of $E$ other than $m$ to successive ordinary ports, in the order of \cref{tab:events}.
At most six ports are needed.
Assign all remaining ports, including the four auxiliary ports, to the following role.
\[
\begin{array}{c|cccc}
 E & A & P_i & R_i & J\\ \hline
 \text{role of remaining ports}&m&p_{i,1}&p'_{i,2}&x_1(J)
\end{array}
\]
We use the same assignment in all 21 packets of $B_E$.
A vertex has the demand of its role, and a clock represents itself.
For any two vertices that do not belong to a common $B_E$, include the edge between them exactly when the corresponding vertices of $S$ are adjacent.

We next define the edges within $B_E$.
First define a graph $D_E$ on the ten ports.
\begin{enumerate}
\item On the auxiliary ports use the path $0,1,2,3$.
\item Give the ordinary ports $4,\ldots,9$ the following neighborhoods among the auxiliary ports, in order.
\[
 \{0\},\quad \{0,1\},\quad \{1,2\},\quad \{0,1,2\},\quad \{3\},\quad \{0,3\}.
\]
\item Among ordinary ports, join the port of $g$ to both initial fronts in the anchor, and the port of the head to the port of the tail in every nonfirst unit.
Add no other edges.
\end{enumerate}
Consequently the ten rows of $D_E$ on the auxiliary ports are distinct and nonconstant.
Indeed, the four rows of the path have supports $\{1\},\{0,2\},\{1,3\},\{2\}$.

Define a spanning tree $T$ on the ports.
Use the edges $02,03,13$ on the auxiliary ports and attach each ordinary port to its least auxiliary nonneighbor in $D_E$.
These three edges connect the auxiliary ports, and the tree is edge-disjoint from $D_E$.
Within each packet use exactly $D_E\cup T$.
Between distinct packets of $B_E$, add the edge between ports $a$ and $b$ exactly when $ab\in E(D_E)$.
This completes the definition of $U$.

The ordinary ports assigned to the vertices of $E$, together with auxiliary port 0 for $m$ when $E=A$, induce a copy of $S[E]$ inside each packet.
Indeed, $T$ has no edge between ordinary ports.
Also, every ordinary port missing 0 in $D_E$ is attached to 0 in $T$, so the chosen representative of $m$ sees the other six representatives of the anchor.

\subsection{Recovering the events}

An untouched packet distinguishes ports.
The extra tree edges inside a packet distinguish copies of the same port.
Together they force all ten labels to occur inside one event.

\begin{lemma}\label{lem:packet}
In every $10$-expression for $U$ and for every event $E$, there is a node $u$ such that $V_u\subseteq B_E$ and $V_u$ contains an entire packet of $B_E$.
The ten vertices of that packet have distinct labels at $u$.
\end{lemma}
\begin{proof}
Fix $E$.
Choose a node $u$ minimal under subtree inclusion among the nodes meeting more than ten packets of $B_E$.
The root meets all 21.
A leaf meets at most one and a unary node has the same vertex set as its child, so $u$ is a union.
Each child meets at most ten packets.
Hence some packet $P$ of $B_E$ is disjoint from $V_u$.

A vertex in $V_u\cap B_E$ has on the four auxiliary vertices of $P$ the row of its port in $D_E$.
Thus vertices at different ports have different labels at $u$ by \cref{lem:labels}.

Suppose no packet of $B_E$ lies entirely in $V_u$.
In each packet meeting $V_u$, choose a tree edge with one endpoint inside $V_u$ and the other outside.
Such an edge exists since $T$ is connected.
If two chosen inside endpoints have the same port, the outside partner of the first sees the first and misses the second.
Indeed, the corresponding pair of ports is an edge of $T$ and hence is absent from $D_E$.
By \cref{lem:labels}, all chosen inside endpoints have distinct labels.
There are more than ten, a contradiction.

Thus $V_u$ contains a whole packet, whose ten vertices use all ten labels.
Every vertex outside $B_E$ has a constant row on the auxiliary vertices of $P$, since all four represent the same role.
Each of the ten labels has a nonconstant row there.
Consequently $V_u$ contains no vertex outside $B_E$.
\end{proof}

\begin{lemma}\label{lem:extract}
We have $\cw(U)\ge10$.
If a $10$-expression for $U$ realizes $d_U$, the \partprob{} instance has a solution.
\end{lemma}
\begin{proof}
An expression using fewer than ten labels would be a $10$-expression contradicting \cref{lem:packet}.
Now fix a $10$-expression realizing $d_U$.
For each $E$ take a subtree and a whole packet in it as in \cref{lem:packet}.
The subtrees are disjoint since the sets $B_E$ are disjoint.
Keep the representatives of $S[E]$ in the chosen packet for every $E$, and keep every clock.
The induced graph is $S$ by construction.
By \cref{lem:change}, restriction preserves all final labels of the kept vertices.
Each chosen subtree retains exactly the representatives of its event, so the restricted expression respects $\events$ and realizes $d_S$.
Apply \cref{lem:packing}.
\end{proof}

\subsection{Building one event}

We will use the following construction each time we introduce an event.
The labels assigned to the roles may already occur in a different subtree.

\begin{lemma}\label{lem:supply}
Let $K\ge10$ and let $E$ be an event.
Given distinct labels in $[K]$ for the roles of $E$, we can construct $U[B_E]$ with every vertex on the label assigned to its role.
The expression has constant size for fixed $K$.
\end{lemma}
\begin{proof}
Build each packet separately on ten distinct port labels with just the edges of $T$.
Take the union of all 21 packets with equal ports on equal labels.
Join the pairs of port labels in $D_E$.
This adds exactly the remaining edges, both within packets and between them.
Finally use \cref{lem:change} to map the ten labels to the prescribed labels of the roles.
The number of packets and the number of operations per packet are constant.
\end{proof}

Two facts about the resulting role classes will be important.
Within $B_A$ the class of $g$ is complete to both initial front classes.
Within a nonfirst unit the head class is complete to the tail class.
Indeed, each role in these pairs has a single port index, and each pair of indices is an edge of $D_E$.
These facts hold for all representatives, including those in different packets.

\section{Building the two expressions}\label{sec:build}

We give an expression for $U$ for each ordering of the items.
Keep the units of each item consecutive in their original order, and assign the resulting list to the slots in order.
Write $J^i$ for the unit in slot $i$.
An item \emph{crosses} a bin boundary if it has units on both sides of that boundary.

\begin{lemma}\label{lem:construct}
For any ordering of the items, we can construct an $11$-expression for $U$ realizing $d_U$ with $O(N)$ operation nodes.
If no item crosses a bin boundary, the same construction uses only ten labels.
In particular this holds for an ordering obtained by listing the triples of a solution consecutively.
\end{lemma}

We give the label assignments before checking the joins.
In this section the name of a role denotes the entire set of vertices representing it.
We identify the seven demands with $1,\ldots,7$ as in \cref{sec:instance}.
A vertex may have a different label temporarily.
In particular the labels 6 and 7 are reserved for the current fronts, including before those fronts have demands $\D_1,\D_2$.

\paragraph{At the start of slot $i$.}
The expression so far builds the subgraph of $U$ induced by the anchor and all units, clocks and transitions of slots before $i$.
The following conditions hold.
\begin{itemize}
\item Label 3 contains $g$ and the earlier clocks, and label 5 contains $h$.
\item For $t=1,2$, label $5+t$ contains precisely $f_{i,t}$.
This front sees all of label 3 and misses $w_i$.
All other vertices of demand $\A_t$ have label $t$ and see every remaining clock.
\item If the preceding unit has a successor in its item, its head is \emph{pending} on label 9.
Otherwise label 9 is empty.
Label 4 contains $m$ and every earlier marker except the pending head.
All labels not mentioned are empty.
\end{itemize}
At $i=0$, use \cref{lem:supply} for $A$, assigning the baseline roles their demands and $f_{0,t}$ label $5+t$.
The complete products noted after \cref{lem:supply} initialize the conditions.

\begin{table}[htbp]
\centering
\caption{Labels in each incoming child. We write $x_t,\alpha,\beta,y$ for the roles of $J^i$.
The last column is used only if $r_i=1$. Its two choices depend on whether the head of $J^i$ is pending at the arrival of $P_i$.}
\label{tab:labels}
\smallskip
\begin{tabular}{@{}lcccccccc@{}}
\toprule
Incoming & 1 & 2 & 6 & 7 & 8 & 9 & 10 & $\delta_i$ on\\
\midrule
$J^i$ and $w_i$ & & & $x_1$ & $x_2$ & $w_i$ & $y$ or $\beta$ & $\alpha$ & \\
$P_i$ & $p_{i,1}$ & $p_{i,2}$ & $q_{i,1}$ & $q_{i,2}$ & & & $f_{i+1,1}$ & 9 or 11\\
$R_i$ & & $p'_{i,2}$ & & $q'_{i,2}$ & & & $f_{i+1,2}$ &\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of \cref{lem:construct}]
Use \cref{lem:supply} to build the three incoming events of each slot with the role labels in \cref{tab:labels}.
We describe the three unions in order.

\paragraph{The unit and its clock.}
Before taking the union with the old expression, add $w_i$ to the unit on label 8 and join 8 to 6 and 7.
For a first unit also join 8 to 9, the label of $y$.
This inserts the edges from $w_i$ to the new $x_t$ without inserting any edge from $w_i$ to the old $f_{i,t}$.

Take the union and join 8 to 1 and 2.
These two classes see every remaining clock by the conditions at the start of the slot.
Join 6 and 7 to 3.
This makes $x_1,x_2$ complete to $g$ and the earlier clocks.
The fronts on the same labels already see all of label 3.

Join 10 to 4 and 5.
Thus the new head sees $m$, all settled markers and $h$.
There are two cases for label 9.
\begin{itemize}
\item If $J^i$ is first, there was no pending head.
Label 9 contains just $y$.
Join 9 to 3 and 5, then merge 9 into 1.
This adds all required edges at $y$ to earlier vertices.
\item Otherwise label 9 contains the previous head and the new tail.
Join 9 to 4 and 10, then merge 9 into 4.
The previous head already sees all of label 4, including its own tail if it has one.
It must see the new head, and the new tail already sees the new head by \cref{lem:supply} and the construction of $D_E$.
The two roles on label 9 remain nonadjacent, exactly as required by \cref{eq:missing}.
\end{itemize}
If $J^i$ has a successor in its item, move 10 to the now empty label 9.
Otherwise merge 10 into 4.
Let $e_i=1$ in the former case and $e_i=0$ in the latter.

\paragraph{The first transition.}
At the union with $P_i$, the old labels $1,\ldots,8$ are occupied, and 9 is occupied exactly when $e_i=1$.
Give $f_{i+1,1}$ label 10.
If $r_i=1$, give $\delta_i$ label 9 when $e_i=0$ and label 11 when $e_i=1$.
The number of labels at this union is
\begin{equation}\label{eq:forward}
             8+e_i+1+r_i=9+e_i+r_i.
\end{equation}

Join 1 and 2 to 8 and join 6 and 7 to 3.
The old occupants of these labels already have all edges requested by these joins.
For the new occupants the joins add precisely the products of each $p_{i,t}$ with $w_i$ and of each $q_{i,t}$ with $g$ and all earlier clocks.
In particular $q_{i,t}$ misses $w_i$.
Join 10 to 3 and 8 so that the new first front sees $g$ and every clock introduced so far.

If $\delta_i$ is present, join its label to 4 and also to the pending head on 9 if $e_i=1$.
Then merge its label into 4.
This makes $\delta_i$ adjacent to $m$ and every earlier marker.
Finally merge 6 into 1 and move 10 to 6.
We have replaced the first front, leaving the second front and $w_i$ on their previous labels.

\paragraph{The second transition.}
At the union with $R_i$, the new second front takes label 10, so there are $9+e_i$ labels.
Join 2 to 8 and 7 to 3.
This gives $p'_{i,2}$ and $q'_{i,2}$ the same neighbors among $g$ and the clocks as their unprimed counterparts.
The old occupants of 2 and 7 already have the requested edges.
Join 10 to 3 and 8.
Merge 7 into 2, move 10 to 7, and merge 8 into 3.

For each track, the old front, $x_t$, the vertices $p_{i,t},q_{i,t}$ and any primed copies see every clock of index greater than $i$ by \cref{tab:edges}.
The same holds for $y$ if present.
Each new front sees all of label 3 and misses the next clock when one exists.
Thus the conditions hold at the start of the next slot.
At the end of the last slot there is no pending head, and the final fronts on 6 and 7 have the prescribed demands $\D_1$ and $\D_2$.
All other vertices also have their required final labels.

The only use of label 11 is in \cref{eq:forward} when $r_i=e_i=1$.
This happens precisely when a bin ends in the middle of an item.
Every slot uses three constant-size event expressions and a constant number of other operations.
The resulting expression has $O(N)$ nodes and can be written in the same order as the slots.
\end{proof}

\section{An ordinary prime graph}\label{sec:demands}

We convert the demand $d_U$ into adjacencies in an ordinary graph $Y$.
We use the construction for a demand missing a label in Szeider's proof of Proposition~A~\cite[Section~4]{Szeider}.
Here the demand takes seven values, so triples suffice to distinguish them.

\subsection{Testing the demands}

Construct $Y$ by the following operations.
\begin{enumerate}
\item Take 21 disjoint copies of $U$.
In each copy add a clique of seven vertices, make the clique complete to the copy, and assign its vertices the seven different demands.
Retain $d_U$ on the original vertices.
Call a copy together with its clique a \emph{core}.
There are no edges between cores.
\item For each three-element subset $I$ of $[7]$, add a \emph{tester} $v_I$.
Make $v_I$ adjacent in each core to exactly the vertices with demands in $I$.
\item Order the triples lexicographically as increasing tuples.
For each $I$ preceding $I'$, add the edge $v_Iv_{I'}$ if and only if $1\in I'$.
Forget all demands.
\end{enumerate}

The edges among testers allow us to merge every processed tester into label 1.
For the converse, we will find an entire core in a subtree that contains too few testers to conceal any distinction between demands.

\begin{lemma}\label{lem:ordinary}
For $K\in\{10,11\}$, an expression for $U$ realizing $d_U$ with $K$ labels gives a $K$-expression for $Y$.
Conversely, if $\cw(Y)\le10$, then $d_U$ is feasible with ten labels.
\end{lemma}
\begin{proof}
First suppose a $K$-expression for $U$ realizes $d_U$.
Build each copy of $U$ with the prescribed final labels.
Add the seven clique vertices one at a time.
Give each new vertex a spare label, join that label to all seven demand labels, and merge the spare label into the demand of the new vertex.
Since the previous clique vertices are included in the joins, this produces the required clique.
Take the union of the cores with identical demands on identical labels.

For each triple $I$ in order, add $v_I$ on a spare label, join that label to the three labels in $I$, and merge the spare label into label 1.
All earlier testers have label 1, so $v_I$ becomes adjacent to them exactly when $1\in I$.
Thus the expression constructs $Y$ using at most $K$ labels.

Conversely, fix a $10$-expression for $Y$.
Choose a node $u$ minimal under subtree inclusion such that $V_u$ contains an entire core.
Each core has more than one vertex, so $u$ is a union and neither child contains a whole core.

Consider one child of $u$.
Each core meeting that child is split by the child.
Since each core is connected, we may choose in each such core a vertex inside the child with a neighbor in the same core outside the child.
The chosen vertices have different exterior neighborhoods, since different cores have no edges between them.
By \cref{lem:labels}, each child meets at most 10 cores.
Thus at least one of the 21 cores is disjoint from $V_u$.

On the seven clique vertices of this untouched core, the testers in $V_u$ have distinct nonzero adjacency rows.
Every vertex of a whole core inside $V_u$ has the zero row.
Hence at most nine testers belong to $V_u$.
For any two distinct demands $a,b\in[7]$, $2\binom{5}{2}=20$ triples contain exactly one of $a,b$.
At least one tester distinguishing $a$ and $b$ therefore lies outside $V_u$.
By \cref{lem:labels}, any two vertices of the whole core with the same label at $u$ have the same demand.

Use \cref{lem:change} to finish the graph at $u$ to $Y[V_u]$ without changing its labels.
Restrict to the original copy of $U$ in the whole core.
Each occupied label now determines a unique demand.
By \cref{lem:change}, mapping every occupied label to that demand realizes $d_U$ with 10 labels.
\end{proof}

We now obtain the two exact values of the width.

\begin{lemma}\label{lem:gap}
The graph $Y$ has clique-width ten if the \partprob{} instance has a solution and eleven otherwise.
An $11$-expression for $Y$ with $O(N)$ nodes can be constructed in polynomial time from the instance alone.
\end{lemma}
\begin{proof}
Every core contains an induced copy of $U$.
Thus $\cw(Y)\ge10$ by \cref{lem:change,lem:extract}.
By \cref{lem:construct}, listing items in input order gives an $11$-expression for $U$ realizing $d_U$.
The construction of \cref{lem:ordinary} copies this expression 21 times and adds a constant number of operations.
This gives the required $11$-expression for $Y$, regardless of whether a partition exists.

Given a solution, listing items triple by triple gives a $10$-expression by the same two lemmas.
Conversely, if $\cw(Y)\le10$, then \cref{lem:ordinary} makes $d_U$ feasible with ten labels and \cref{lem:extract} gives a solution.
\end{proof}

\subsection{Primeness}

The testers separate demands, and the auxiliary ports and the tree $T$ separate vertices of a single demand.
We use the following observation repeatedly.
If two vertices of a module are distinguished by a third vertex, the third vertex must belong to the module.

\begin{lemma}\label{lem:prime}
The graph $Y$ is prime.
\end{lemma}
\begin{proof}
Suppose $X$ is a proper module of $Y$ with at least two vertices.

\paragraph{Locating $X$ in one core.}
If $X$ meets two cores, it contains both cores in full.
Indeed, if one is split by $X$, connectivity gives an edge of that core from a vertex in $X$ to a vertex outside $X$.
The outside endpoint misses every vertex of the other core, a contradiction.
Every tester has both neighbors and nonneighbors in a whole core, so all testers would belong to $X$.
Each core vertex sees some testers and misses others, forcing every vertex into $X$.

Two distinct testers in $X$ would force a clique vertex from each core into $X$, by choosing a demand in the symmetric difference of the two triples.
A tester and a core vertex in $X$ would force a neighbor of the tester in a different core into $X$.
Both possibilities have just been excluded.
Hence $X$ lies in one core, and all its vertices have one demand since the testers distinguish every pair of demands.

\paragraph{Excluding the added clique.}
Every vertex of the copy of $U$ misses a vertex of a different demand in the same copy.
For a vertex on either track, choose a marker of another event.
For $m$ or a marker, choose a track vertex of another event.
For $g,h$ or a clock, choose a transition marker $\delta_i$.
There is at least one bin end.
In each case the chosen vertex lies outside $X$ if the original vertex lies in $X$.
It sees every added clique vertex.
Thus $X$ cannot contain both an original vertex and a clique vertex.
Since the clique vertices have distinct demands, $X$ lies in the copy of $U$.

\paragraph{Separating vertices within the copy.}
Two clocks $w_i,w_j$ with $i\ne j$ are distinguished by a representative of $f_{i,1}$, whose demand differs from theirs.
Consequently $X$ meets some $B_E$.

Suppose $X$ contains vertices at the same port $a$ in two distinct packets of $B_E$.
For every tree neighbor $b$ of $a$, the vertex at $b$ in each of these packets distinguishes the two vertices at $a$, since $ab$ is absent from $D_E$.
Both vertices at $b$ must belong to $X$.
Propagation along $T$ puts both whole packets into $X$.
Every event uses at least two demands, a contradiction.

If $X$ contains vertices at different ports of $B_E$, their rows on the auxiliary ports of $D_E$ differ in some coordinate.
In every packet other than their own, the vertex at this auxiliary port must belong to $X$.
There are at least 19 such packets, contradicting the preceding paragraph.

Finally, a vertex of $B_E$ and a vertex outside $B_E$ have respectively a nonconstant and a constant row on the four auxiliary ports of any other packet of $B_E$.
These rows are the same in every such packet.
A coordinate where they differ again forces one port of multiple packets into $X$.
This excludes every possible second vertex of $X$.
\end{proof}

\section{From ten to every larger bound}\label{sec:finish}

We prove \cref{thm:main} by raising the recognition threshold one unit at a time.
For a graph $X$, define $L(X)$ as follows.
\begin{itemize}
\item Take two disjoint copies of $X$ with no edges between the copies.
Call their vertices \emph{copy vertices}.
\item For each copy vertex $x$, add a new vertex adjacent only to $x$.
\item Add an apex $a$ adjacent to exactly the copy vertices.
\end{itemize}
The apex will exclude a label from one copy along the path from $a$ to the root.
The private neighbors will propagate this restriction to the rest of the expression.

We include the proof of Szeider's threshold equivalence to specify how the labels of the smaller expression are chosen.
\begin{lemma}[{\cite[Proposition~4(a)]{Szeider}}]\label{lem:lift}
For every graph $X$ and every integer $K\ge3$,
$\cw(L(X))\le K$ if and only if $\cw(X)\le K-1$.
\end{lemma}
\begin{proof}
If $X$ is empty, $L(X)$ consists only of $a$.
Assume $X$ is nonempty.

First suppose $\cw(X)\le K-1$.
In a $(K-1)$-expression for $X$, replace each creation of $x$ by the creation of $x$ together with its private neighbor on label $K$, joining the pair locally.
No later operation of the original expression touches label $K$.
Merge the copy vertices into label 1.
Take the union of two copies of this expression, add $a$ on label 2, and join labels 1 and 2.
Since $K\ge3$, the private neighbors remain separate from $a$.
For fixed $K$, the resulting $K$-expression for $L(X)$ has size linear in the size of the expression for $X$.

Conversely, fix a $K$-expression for $L(X)$.
Consider the path from the leaf of $a$ to the root.
For each copy, mark the first node on this path containing all its copy vertices.
Let $A$ be the set of copy vertices of the copy whose mark is reached first, breaking ties arbitrarily.
Write $u$ for its marked node.

We show that the vertices of $A$ present at any node use at most $K-1$ labels.
At every node on the path strictly below $u$, some copy vertex of the other copy is outside.
That vertex sees $a$ and misses every vertex of $A$.
Thus the label of $a$ differs from all labels used on $A$ there.
At the union $u$, this distinction persists on the child containing $a$.
Every incoming vertex of $A$ also differs in label from $a$ by the required crossing edge to $a$.
This covers the case of equal marks.
Above $u$ no new vertex of $A$ enters, so the number of labels on $A$ cannot increase.

Now suppose that at a node not containing $a$, the vertices of $A$ use all $K$ labels.
By \cref{lem:labels}, every vertex at that node must see the exterior vertex $a$, since every label there occurs on a vertex of $A$.
Thus all private neighbors are outside.
The private neighbor of each present vertex of $A$ distinguishes it from all other present vertices of $A$.
Hence a relabeling cannot merge two of the $K$ labels on $A$.
A join preserves the labels and a union retains all the labels of its children.
It follows inductively that all $K$ labels remain occupied on $A$ as long as $a$ is absent, since at each such node the same argument excludes all private neighbors.
At the first union with a child containing $a$, the required crossing edges from $a$ to the vertices of $A$ in the other child would exclude all $K$ labels for $a$.
This is impossible.

Finally restrict the expression to $A$.
At each node, encode the labels occupied on $A$ by an injection into $[K-1]$.
At a union choose the injection on the combined set of labels and use its restrictions on the two children.
We may align the child expressions with these restrictions by permutations of their alphabets.
A join acts on the encoded labels if both occur.
For a relabeling with both labels present, merge the encoded labels.
If the destination is absent, keep the same encoded label for the renamed class, and if the source is absent, omit the operation.
Suppress empty subtrees and one-sided unions.
This constructs a $(K-1)$-expression for the copy of $X$ on $A$.
\end{proof}

The operation $L$ also enforces primeness.

\begin{lemma}\label{lem:liftprime}
If $X$ has at least two vertices, then $L(X)$ is prime.
\end{lemma}
\begin{proof}
Let $C$ be the set of copy vertices, and denote the private neighbor of $x\in C$ by $x'$.
We have $|C|\ge4$.
Let $Z$ be a module containing at least two vertices.

First suppose $a,x'\in Z$.
Every $y\in C\setminus\{x\}$ sees $a$ and misses $x'$, so all such $y$ belong to $Z$.
Each $y'$ then distinguishes $y$ from $a$, so $y'\in Z$.
Now $x$ distinguishes $x'$ from any of these $y'$.
Thus $Z$ is the whole graph.

It suffices to force the apex and a private neighbor into $Z$.
The apex and a copy vertex force the private neighbor of that vertex.
A copy vertex and any private neighbor force the apex.
Two copy vertices force their private neighbors, and two private neighbors force their respective copy vertices.
This covers every pair in $Z$.
\end{proof}

We finish by bounding the size of the reduction and verifying the two possible widths after each application of $L$.

\mainresult*
\begin{proof}
For $k=10$, map a unary \partprob{} instance to $Y$.
If the input violates the numerical conditions, first replace it by the instance with $B=15$ and sizes $4,4,4,6,6,6$, before scaling.
This is a valid no-instance since every triple has even sum.

There are $3N+1$ events and $N$ clocks.
Each event contributes $21\cdot10$ vertices to $U$.
Consequently
\[
\begin{aligned}
 |V(U)|&=210(3N+1)+N=631N+210,\\
 |V(Y)|&=21\bigl(|V(U)|+7\bigr)+\binom{7}{3}=21(631N+217)+35 .
\end{aligned}
\]
The scaled sum $N$ is three times the original sum, which is bounded by the unary input length.
For each unit we store its item and position.
For each vertex we store its core, event, packet, port and role when applicable, and the clock index or tester triple when applicable.
The rules in \cref{sec:instance,sec:blocks,sec:demands} now test adjacency by a constant number of lookups and comparisons on $O(\log N)$-bit indices.
Scanning all pairs produces an adjacency matrix or explicit adjacency lists in $O(N^2)$ operations on logarithmic words and in polynomial bit time.

By \cref{lem:gap,lem:prime}, $Y$ is prime and has width ten on yes-instances and eleven on no-instances.
An $11$-expression for $Y$ can be supplied in either case.
For fixed $k>10$, apply $L$ exactly $k-10$ times.
If $\cw(X)=q\ge10$, then \cref{lem:lift} with $K=q+1$ and $K=q$ gives $\cw(L(X))=q+1$.
The forward construction in that lemma transforms the supplied expression into one for $L(X)$ using one additional label.
By \cref{lem:liftprime}, every resulting graph is prime.
Each step changes the order $n$ to $4n+1$ and takes polynomial time.
There are a fixed number of steps, so both the graph and its $(k+1)$-expression are produced in deterministic polynomial time.

The output width is $k$ on yes-instances and $k+1$ on no-instances.
By \cref{lem:source}, distinguishing these two cases is NP-hard.
Omitting the expression gives a many-one reduction to ordinary recognition, which belongs to $\mathrm{NP}$ by \cref{lem:certificate}.
\end{proof}


\begin{thebibliography}{99}
\bibitem{Bonnet}
\'Edouard Bonnet.
\newblock \href{https://arxiv.org/abs/2612.04558v1}{Constant-factor hardness of treewidth and related parameters}.
\newblock Preprint, arXiv:2612.04558, 2026.

\bibitem{CHLRR}
Derek G. Corneil, Michel Habib, Jean-Marc Lanlignel, Bruce Reed, and Udi Rotics.
\newblock \href{https://doi.org/10.1016/j.dam.2011.03.020}{Polynomial-time recognition of clique-width $\le 3$ graphs}.
\newblock \emph{Discrete Applied Mathematics}, 160(6):834--865, 2012.

\bibitem{CPS}
D.~G. Corneil, Y.~Perl, and L.~K. Stewart.
\newblock \href{https://doi.org/10.1137/0214065}{A linear recognition algorithm for cographs}.
\newblock \emph{SIAM Journal on Computing}, 14(4):926--934, 1985.

\bibitem{CO}
Bruno Courcelle and Stephan Olariu.
\newblock \href{https://doi.org/10.1016/S0166-218X(99)00184-5}{Upper bounds to the clique width of graphs}.
\newblock \emph{Discrete Applied Mathematics}, 101(1--3):77--114, 2000.

\bibitem{DJP}
Konrad K. Dabrowski, Matthew Johnson, and Dani\"el Paulusma.
\newblock \href{https://doi.org/10.1017/9781108649094.002}{Clique-width for hereditary graph classes}.
\newblock In A.~Lo, R.~Mycroft, G.~Perarnau, and A.~Treglown, editors, \emph{Surveys in Combinatorics 2019}, pages 1--56. Cambridge University Press, 2019.

\bibitem{EGW}
Wolfgang Espelage, Frank Gurski, and Egon Wanke.
\newblock \href{https://doi.org/10.7155/jgaa.00065}{Deciding clique-width for graphs of bounded tree-width}.
\newblock \emph{Journal of Graph Algorithms and Applications}, 7(2):141--180, 2003.

\bibitem{FRRS}
Michael R. Fellows, Frances A. Rosamond, Udi Rotics, and Stefan Szeider.
\newblock \href{https://doi.org/10.1137/070687256}{Clique-width is NP-complete}.
\newblock \emph{SIAM Journal on Discrete Mathematics}, 23(2):909--939, 2009.

\bibitem{GJ}
Michael R. Garey and David S. Johnson.
\newblock \emph{Computers and Intractability: A Guide to the Theory of NP-Completeness}.
\newblock W.~H. Freeman, 1979.

\bibitem{HS}
Marijn Heule and Stefan Szeider.
\newblock \href{https://doi.org/10.1145/2736696}{A SAT approach to clique-width}.
\newblock \emph{ACM Transactions on Computational Logic}, 16(3):24:1--24:27, 2015.

\bibitem{HO}
Petr Hlin\v{e}n\'{y} and Sang-il Oum.
\newblock \href{https://doi.org/10.1137/070685920}{Finding branch-decompositions and rank-decompositions}.
\newblock \emph{SIAM Journal on Computing}, 38(3):1012--1032, 2008.

\bibitem{HOSG}
Petr Hlin\v{e}n\'{y}, Sang-il Oum, Detlef Seese, and Georg Gottlob.
\newblock \href{https://doi.org/10.1093/comjnl/bxm052}{Width parameters beyond tree-width and their applications}.
\newblock \emph{The Computer Journal}, 51(3):326--362, 2008.

\bibitem{KS}
Tuukka Korhonen and Marek Soko\l{}owski.
\newblock \href{https://doi.org/10.1145/3618260.3649732}{Almost-linear time parameterized algorithm for rankwidth via dynamic rankwidth}.
\newblock In \emph{Proceedings of the 56th Annual ACM Symposium on Theory of Computing (STOC)}, pages 1538--1549, 2024.

\bibitem{Oum}
Sang-il Oum.
\newblock \href{https://doi.org/10.1016/j.dam.2016.08.006}{Rank-width: Algorithmic and structural results}.
\newblock \emph{Discrete Applied Mathematics}, 231:15--24, 2017.

\bibitem{OS}
Sang-il Oum and Paul Seymour.
\newblock \href{https://doi.org/10.1016/j.jctb.2005.10.006}{Approximating clique-width and branch-width}.
\newblock \emph{Journal of Combinatorial Theory, Series B}, 96(4):514--528, 2006.

\bibitem{Szeider}
Stefan Szeider.
\newblock \href{https://doi.org/10.5281/zenodo.25071328}{Computing clique-width up to 6 in polynomial time}.
\newblock Zenodo, version 1, December 10, 2026.
\newblock \href{https://doi.org/10.5281/zenodo.25071328}{doi:10.5281/zenodo.25071328}.
\end{thebibliography}
\end{document}